%% file: arcs.tex
\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=25mm,bottom=26mm]{geometry}
\usepackage{xcolor,needspace,booktabs}
\definecolor{ink}{HTML}{194560}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Quadratic roots modulo primes in short arcs},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\subsect}[1]{\par\Needspace{3.5\baselineskip}\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{\detokenize{#1}}}}
\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ov}{\overline}
\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}
\newcommand{\cD}{\mathcal D}
\newcommand{\cG}{\mathcal G}
\newcommand{\cR}{\mathcal R}
\newcommand{\cY}{\mathcal Y}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\PP}{\mathbb P}
\newcommand{\br}[2]{[#1,#2]_Q}
\newcommand{\ls}{\mathrel{\ll_\eps}}
\DeclareMathOperator{\lcm}{lcm}
\makeatletter
\renewcommand*\l@section{\vskip2.8pt\@dottedtocline{1}{0pt}{1.8em}}
\makeatother
\newcommand{\T}{\mathbb T}
\newcommand{\wh}{\widehat}
\newcommand{\cL}{\mathcal L}
\begin{document}
\begin{center}
{\LARGE\bfseries Quadratic roots modulo primes in short arcs\par}
\vspace{11pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}
\begin{abstract}
Let $F$ be a fixed integral quadratic polynomial with
nonsquare discriminant. For each prime $N<p\le 2N$ put
a point at $r/p$ for every root $r$ of $F$ modulo $p$.
We obtain a relative asymptotic for the number of points
in every arc of length at least $N^{-1/38+\eps}$. For
the differences of pairs of points the corresponding
length is $N^{-1/12+\eps}$. At this shorter length we
also obtain a relative asymptotic in mean square over
translates of the arc. We bound the Hausdorff dimension
of the centres where the relative asymptotic fails
infinitely often.

We estimate the second moment in frequency of the
exponential sums over roots. We first truncate a
trigonometric polynomial on the original points.
In a complete moment on projective lines this reduces
the cost of repeated poles. The estimates allow two
weights on a factorisation of the modulus, including
an arbitrary coefficient on the shorter factor and
the M\"obius function on the longer one. We also treat
moving endpoints. For fixed $1<\beta<\alpha<38/37$
the proportion of $X<n\le2X$ for which $F(n)$ has
a prime divisor in $(X^\beta,X^\alpha]$ tends to
$\log(\alpha/\beta)$.
\end{abstract}
\tableofcontents
\clearpage
\input{question}
\input{weighted}
\input{spacing}
\input{sieve}
\input{bases}
\input{small}
\input{poles}
\input{orders}
\input{moving}
\input{divisors}
\input{inverse}
\input{references}
\end{document}

%% file: question.tex
\section{Two lengths of arc}\label{sec:question}

The roots of $x^2+1$ modulo $5$ are $2,3$ and those
modulo $13$ are $5,8$. Two differences are especially
small,
\[
              \frac25-\frac5{13}=\frac1{65},
       \qquad \frac35-\frac8{13}=-\frac1{65}.
\]
An arc of radius $1/60$ about zero contains neither of
the points from $13$. Centred at either point from $5$
it contains one. We ask how the count changes when the
centre may run over all the roots from a dyadic interval
of primes. We compare this with prescribing the centre
in advance. The example illustrates the dependence on
the centre. The estimates below concern growing prime
denominators.

Fix
\[
  F(x)=ax^2+bx+c\in\Z[x],\qquad a>0,\qquad
                  \Delta_F=b^2-4ac\ \text{nonsquare}.
\]
Write $\cR(k)$ for the set of integers $0\le r<k$ with
$k\mid F(r)$, and $\rho(k)$ for its cardinality. For
$N\ge2$ let $\cL_F(N)$ consist of the points $r/p$ in
$\T=\R/\Z$ with $N<p\le2N$ prime and $r\in\cR(p)$.
Write $P_F$ for the number of these points, counted
with multiplicity. We have
\begin{equation}\label{eq:size}
                         P_F\sim N/\log N
\end{equation}
by the prime number theorem in fixed progressions.
Indeed, outside a finite set of primes, $\rho(p)$ is
one plus the primitive quadratic character of
$\Q(\sqrt{\Delta_F})$ at $p$.

For an arc $J\subset\T$ of length $\Delta$ put
$C_F(J)=\sum_{x\in\cL_F(N)}\ind_J(x)$. Either
endpoint may be included or excluded. For a second
such polynomial $F'$ put
\[
 C_{F,F'}(J)=
    \sum_{x\in\cL_F(N)}\ \sum_{x'\in\cL_{F'}(N)}
                                \ind_J(x-x').
\]
These are ordered pairs. We allow $F'=F$ and include
the diagonal. All logarithms are natural.

\begin{thm}\label{th:arc}
For every fixed $\sigma>0$ the following estimates are
uniform over the indicated arcs. If $\Delta\ge N^{-1/38+\sigma}$,
then
\begin{equation}\label{eq:fixed}
                   C_F(J)=(1+o(1))\Delta P_F .
\end{equation}
If $\Delta\ge N^{-1/12+\sigma}$, then
\begin{align}
  \int_{\T}\abs{C_F(t+J)-\Delta P_F}^2\dd t
                 &=o\big((\Delta P_F)^2\big),\label{eq:mean}\\
  C_{F,F'}(J)&=(1+o(1))\Delta P_F P_{F'} .\label{eq:pairs}
\end{align}
All three relative errors save a power of $N$.
\end{thm}

For example, arcs of length $N^{-1/14}$ are covered
by \eqref{eq:mean} and \eqref{eq:pairs}. The mean spacing of
the individual points has order $(\log N)/N$, much
smaller than the lengths in this theorem.
Pairs having the same prime denominator may be discarded
in \eqref{eq:pairs}, since there are $O_F(N)$ of them
with the constant also depending on $F'$.

\subsect{Keeping a centre for all sizes}
For $1/38\le u<1/12$ let $E_F(u)$ be the set of
$t\in\T$ such that
\[
  \limsup_{N\to\infty}
    \sup_{\substack{t\in J\\ |J|\ge N^{-u}}}
      \abs{\frac{C_F(J)}{P_F |J|}-1}>0.
\]
Write $y(u)=\min(1/30-4u/15,1/24-u/2)$.

\begin{thm}\label{th:dim}
The Hausdorff dimension satisfies
\[
                 \dim_{\rm H} E_F(u)\le 1-y(u)/u .
\]
\end{thm}

In particular the bound is zero at $u=1/38$ and
$2/3$ at $u=1/20$. For almost every $t$, the relative
asymptotic holds for every $u<1/12$, simultaneously
for all arcs of length at least $N^{-u}$ containing
$t$, as $N$ tends to infinity through real values.
For this take a countable sequence of exponents
increasing to $1/12$. The dimension bound alone does
not exclude any particular centre from the exceptional
set.

\subsect{Prime divisors}
To test $p\mid F(n)$ for $X<n\le2X$ and $p>2X$ we
need the arc $(X/p,2X/p]$. Its position is prescribed
and varies with $p$. We will control the two moving
ends by separate arguments for the two types of sums
in the sieve.

\begin{thm}\label{th:div}
Fix $0\le\kappa<1/37$ and put
$\delta_0=(1-37\kappa)/68$.
For intervals $I\subset [X,2X]$ and $J_0\subset[1,X^{1+\kappa}]$,
\begin{equation}\label{eq:primefactor}
 \sum_{n\in I\cap\Z}\ \sum_{\substack{p\in J_0\\p\mid F(n)}}1
     =|I|\sum_{p\in J_0}\frac{\rho(p)}p+
                  O_{F,\kappa,\eps}(X^{1-\delta_0+\eps}).
\end{equation}
In particular for $1<\beta<\alpha<38/37$,
\[
 \lim_{X\to\infty}\frac1X
 \#\{X<n\le2X:\exists\ p\mid F(n),\ X^\beta<p\le X^\alpha\}
                         =\log(\alpha/\beta).
\]
\end{thm}

Here $|I|$ is real length and $p$ always denotes a
prime. The last assertion follows by partial summation
from \eqref{eq:primefactor} and the prime number theorem
in fixed progressions. There is at most one such
prime for each $n$ when $X$ is sufficiently large, since
$F(n)\ll_F X^2$.

The proof also allows weights on two divisors.
For example, write $F(n)=d_1 b' d_2$ with the
Liouville function on $d_1$ and the M\"obius function
on $d_2$. In \eqref{eq:remainder} we reduce the mean of
$\lambda(F(n))$ to such a sum with
$d_1d_2>X^{1+\kappa}$. This leaves a signed sum
in which the three factors may have comparable size.

\subsect{Previous work}
Duke, Friedlander and Iwaniec \cite{DFI} for $\Delta_F<0$
and T\'oth \cite{Toth} for $\Delta_F>0$ proved
equidistribution at prime moduli. See also Homma
\cite{Homma} for a discrepancy estimate in the imaginary
case, Musicantov and Zehavi \cite[Theorem~1.2]{MZ} for
restrictions by a sector for $x^2+1$, and Na
\cite[\S2]{Na} for an example with ray classes.
Theorem~1.1 of \cite{Sectors} bounds a sum of discrepancies
over cells testing several coordinates of a root at once.
The power saving in
\cite[Theorem~1.1 and Corollary~1.2]{Neighbors} gives
\eqref{eq:fixed} for $\Delta\ge N^{-1/56+\sigma}$
and the last assertion of Theorem~\ref{th:div} for
$\alpha<56/55$. It also allows further conditions on
residues. Our improvement in the lengths comes from
keeping the frequencies together through the completion
of the sums.

For integer moduli, Hooley \cite{Hoo} obtained quantitative
equidistribution. For roots of $x^2-D$ with $D>1$
squarefree, Marklof and Welsh \cite[Theorems~1.1 and~1.2]{MW}
and Li and Welsh \cite[Theorems~1--3]{LW} obtained
fine-scale laws, including a pair correlation density.
Krishnan \cite[Theorem~1]{Krishnan} gives
an effective pair estimate. These laws concern all integer
denominators and reach the scale of the mean spacing.
In \eqref{eq:pairs} both denominators are prime, and the
quantity being tested is a difference in an arbitrary
arc of the larger lengths specified there.

Grimmelt and Merikoski \cite[Theorem~1.2]{GQ} allow the
polynomial itself to vary. For $ax^2+h_0$ with
$1\le a\le X^{o(1)}$, $1\le h_0\le X^{1+o(1)}$
squarefree and $(a,h_0)=1$, they estimate the arc count
for primes up to $X$ with an error $o(\pi(X))$.
For divisibility tests with arithmetic weights see
Ngo \cite[Theorem~1.1]{Ngo} on multiples of a prescribed
divisor and Grimmelt and Merikoski
\cite[Theorems~1.4 and~1.5]{GQ} for sums of Type~I
and Type~II. We use the kernel theorem of the latter authors
\cite[Theorem~1.1]{GK} in one range of the shorter
factor. We will also use the representation of roots
and the count of returns from \cite[\S\S2--6]{Neighbors}.
Section~\ref{sec:bases} states these inputs in the
normalisations needed here.

%% file: weighted.tex
\section{The second moment in frequency}\label{sec:weighted}

Let $\tau(k)$ be the number of positive divisors of $k$,
$e(t)=\exp(2\pi i t)$ and $e_k(t)=e(t/k)$. The
notation $U\ls V$ allows a factor $N^\eps$ for every
$\eps>0$, with constants depending on $F$, the fixed
divisor exponent and $\eps$. We also allow fixed
constants in bounds for the sizes of dyadic variables.

\subsect{Lists}
Fix $B\ge1$ and an interval $I\subset (N,2N]$.
For each $m_0\le\sqrt{2N}$ and $\theta_0\in\cR(m_0)$
choose an interval $J(m_0,\theta_0)$. Take all triples
$(m_0,d_0,r)$ satisfying
\begin{equation}\label{eq:list}
 \begin{split}
  & k=m_0d_0\in I,\quad r\in\cR(k),\quad
      \theta_0=r\bmod m_0,\quad d_0\in J(m_0,\theta_0),\\
  & x=r/k,\qquad w=\alpha(m_0,\theta_0)g(d_0).
 \end{split}
\end{equation}
The last line gives the point and weight of the triple.
A repeated point retains all its weights. Require
$|\alpha(m_0,\theta_0)|\le\tau(m_0)^B$ and
$|g(d)|\le\tau(d)^B$ for $d\le2N$. Allow either of
the following choices of $g$.
\begin{enumerate}
\item The indicator of the primes.
\item A complex multiplicative function for which, on
primes $z<p\le 2N$, $z=(2N)^{1/3}$, we have $g(p)=G(p)$
for a function on $(z,2N]$ satisfying
$\norm G_\infty+\operatorname{Var}_{(z,2N]} G\ll(\log(2N))^B$.
\end{enumerate}
The Liouville function $\lambda(d)=(-1)^{\Omega(d)}$,
the M\"obius function $\mu$ and $\lambda*\mu$ are examples,
where $*$ denotes Dirichlet convolution and $\Omega$
counts prime factors with multiplicity. We also allow
$g(d)=(\log d)\ind_{\{d\ {\rm prime}\}}$ by partial
summation, with a logarithmic loss. For this last choice
we relax the size bound on $g$ by the same logarithm.
All the data are independent of frequency. Write
\[
           S_h=\sum w e(hx)
\]
for the sum over \eqref{eq:list}. One recovers
$\cL_F(N)$ by taking $m_0=1$, the prime indicator,
the full intervals and $\alpha=1$ there.

\begin{thm}\label{th:energy}
For $1\le H\le N^{1/12}$ put
\[
 Y=Y(N,H)=\min\left(N^{1/24}H^{-1/2},
     \max\left(N^{1/28}H^{-3/7}, N^{1/30}H^{-4/15}\right)\right).
\]
Uniformly for the lists above,
\begin{equation}\label{eq:energy}
                \sum_{1\le |h|\le H}|S_h|^2\ls \frac{N^2}{Y}.
\end{equation}
\end{thm}

Three values explain the role of $Y$. At $H=1$ the
saving for $S_1$ is $N^{1/56}$, up to $N^\eps$.
For $H=N^{1/38}$ we have $Y=H$, the point where
Cauchy's inequality gives a bound of order $N^{1+\eps}$
for the sum of the absolute values. Finally for
$H=N^{1/12-\sigma}$, $0\le\sigma\le1/21$, we have
$Y=N^{\sigma/2}$. The square sum still saves a power
on $N^2$ for every fixed positive $\sigma$ in this range.

\subsect{Method}
By duality we can test the points against a trigonometric
polynomial of degree $H$, mean zero and $L^2$ norm one. The first step in Section~\ref{sec:spacing}
is to bound the number of points in intervals of length
$1/N$. This pays for truncating large values of the
test polynomial \emph{before} replacing the set of
points by complete projective lines.

The sieve in Section~\ref{sec:sieve} produces two types
of sums at a common stopping height $Y$. For short
factors the diagonal is an equality $h/m=h'/m'$, which
we count with the coefficients of the test polynomial.
For larger factors we use a cut at Farey neighbours.
An entry of the resulting complete moment is indexed
by a rational pole. If several copies have the same
pole, their signed frequencies can add to zero. The
contribution then involves an integral of translates
of the truncated polynomial. We bound two of its
factors in mean square and the others by the truncation
height.

Section~\ref{sec:orders} combines the estimates. To
count divisors in Section~\ref{sec:divisors} we also
need the phases of the endpoints. Section~\ref{sec:moving}
uses two real parameters for these phases when one
arithmetic weight is free. Section~\ref{sec:inverse}
gives an application to a truncated Dirichlet inverse.

%% file: spacing.tex
\section{From frequencies to arcs}\label{sec:spacing}

\begin{lem}\label{lem:space}
In a circular interval of length $1/N$ the sum of the
absolute weights of a list is $\ls1$. For $T\ge1$ we have
\begin{align}
  \sum |w|\,|P(x)|^2&\ls (N+T)\norm P_2^2
            &&\text{for }\deg P\le T,\label{eq:dual}\\
  \sum_{|h|\le T}|S_h|^2&\ls N(N+T).\label{eq:ls}
\end{align}
Here $P$ is a trigonometric polynomial and the norm
uses probability measure on $\T$.
\end{lem}
\begin{proof}
Before counting factorisations, each $r/k$ is within
$O_F(1/N)$ of a fraction $z_2/(au)$ with
$u\asymp_F\sqrt N$, $(z_2,u)=1$, by
\cite[Lemma~2.1]{Neighbors}. Distinct such fractions
are separated by $\gg_F1/N$. The fraction determines
$z_2,u$ after multiplying by $a$ and reducing. In the
basis giving that fraction the top left entry $t$
satisfies $tz_2\equiv1\bmod u$, $|t|\ll_F\sqrt N$.
There are $O_F(1)$ choices. The remaining entry is
$(tz_2-1)/u$. The matrix and one of a bounded number
of forms determine $k,r$. Thus the number of roots
in the interval is bounded. Restoring the factorisations
and weights costs $\ls1$ per root.

Partition the circle into $\lceil N\rceil$ equal
intervals. On each, the maximum of $|P|^2$ is at
most its average there plus the integral of
$2|P P'|$ there. Sum and use $\norm{P'}_2\le2\pi T\norm P_2$
to obtain \eqref{eq:dual}. Apply Cauchy's inequality
with $\sum|w|\ls N$ and duality to get \eqref{eq:ls}.
\end{proof}

Write $Y_\Delta=Y(N,1/\Delta)$, $S_0=\sum w$,
and $D(J)=\sum w(\ind_J(x)-\Delta)$.
For two lists we distinguish the second by primes on
its variables. It may use a different quadratic.

\begin{prop}\label{prop:arcs}
Assume Theorem~\ref{th:energy}. Then
\begin{equation}\label{eq:point}
       |D(J)|\ls N\sqrt{\Delta/Y_\Delta}
                         \qquad(N^{-1/38}\le\Delta\le1).
\end{equation}
For $N^{-1/12}\le\Delta\le1$ we have
\begin{align}
        \int_{\T}|D(t+J)|^2\dd t&\ls N^2\Delta^2/Y_\Delta ,
                                                    \label{eq:square}\\
 \abs{\sum_{x,x'}w\ov{w'}(\ind_J(x-x')-\Delta)}
               &\ls N^2\Delta/Y_\Delta .             \label{eq:pair}
\end{align}
\end{prop}
\begin{proof}
For \eqref{eq:point} convolve the indicator with a
nonnegative smooth function of integral one supported
in a circular interval of radius $\omega=N^{-1/38+\eta}$
about zero. Use a fixed rescaled function and take $\eta>0$
arbitrarily small. The errors at the endpoints cost
$\ls N\omega$ by Lemma~\ref{lem:space}. On a block
$H/2<|h|\le H\le N^{1/38}$ the nonzero frequencies
contribute
\[
           \ls N\min(\Delta,1/H)\sqrt{H/Y(N,H)}
\]
by Cauchy's inequality. Up to constants this bound
is largest at $H=1/\Delta$, since $1/Y$ is nondecreasing
and grows at most as $H^{1/2}$. The tail after $N^{1/38}$
is negligible by rapid decay. Also
$\sqrt{\Delta/Y_\Delta}\ge N^{-1/38}$ in this range.
Absorb the logarithms and $\eta$ into $\eps$.

For \eqref{eq:square} use Parseval without smoothing.
Up to $H=N^{1/12}$ a block costs
$\ls N^2\min(\Delta,1/H)^2/Y(N,H)$. The largest
bound occurs at $1/\Delta$. For \eqref{eq:pair}
smooth at radius $1/N$, at a cost $\ls N$ for all
endpoint pairs by Lemma~\ref{lem:space}, and apply
Cauchy's inequality to the product of the two Fourier
sums. This gives the same block bound with a single
power of $\min(\Delta,1/H)$.
For $H>N^{1/12}$ use \eqref{eq:ls}, retaining rapid
decay beyond $N$ in the pair estimate. The two tails
are respectively $\ls N^{2-1/6}$ and $\ls N^{2-1/12}$,
which suffice by the same growth property of $1/Y$.
\end{proof}

These estimates give Theorem~\ref{th:arc} by
\eqref{eq:size}. For example, in \eqref{eq:point}
the ratio to $N\Delta$ is $\ls(\Delta Y_\Delta)^{-1/2}$
and $\Delta Y_\Delta\ge N^\sigma$ in \eqref{eq:fixed}.

\subsect{Several differences from the same point}
For a fixed $l\ge1$ take $l+1$ lists indexed by
$0,\ldots,l$. In the list with index $j$ write
$S_{0,j}$ for the total weight. Given arcs $J_j$ of
lengths $\Delta_j\ge N^{-1/12}$, $1\le j\le l$, we have
\begin{multline}\label{eq:star}
 \sum_{x_0,\ldots,x_l}w_0
       \prod_{j=1}^l w_j\ind_{J_j}(x_j-x_0)
   = S_{0,0}\prod_{j=1}^l\Delta_j S_{0,j}\\
     +O_\eps\left(N^{l+1+\eps}
            \frac{\prod_{j=1}^l\Delta_j}{\min_{1\le j\le l}Y_{\Delta_j}}\right).
\end{multline}
Indeed $D_j(t+J_j)$ changes by $\ls1$ on moving $t$
by at most $1/N$. By \eqref{eq:square} and Lemma~\ref{lem:space},
averaging on intervals of this length about each $x_0$ gives
\[
 \sum_{x_0}|w_0||D_j(x_0+J_j)|^2\ls
                         N^3\Delta_j^2/Y_{\Delta_j}.
\]
Expand the product of the counts about their means.
Each linear term uses \eqref{eq:pair}, conjugating
the weights of the zeroth list first. In higher terms
use the last bound and Cauchy's inequality on two
discrepancies, and the bound $\ls N\Delta_j$ from
spacing for each remaining one.
\subsect{The maximum over subarcs}
We will use
\begin{equation}\label{eq:maxarc}
 \int_{\T}\sup_{J'\subset t+J}|D(J')|^2\dd t
                      \ls N^2\Delta^2/Y_\Delta
                         \qquad(N^{-1/12}\le\Delta\le1),
\end{equation}
where $J'$ runs over arcs. Subdivide $J$ dyadically
down to the last level at which the length is at least
$N^{-1/12}$. At level $j$, the integral of the squared
maximum over the $2^j$ pieces after translation is at
most the sum of their bounds in \eqref{eq:square}.
This is $\ls N^2\Delta^2 2^{-j/2}/Y_\Delta$ by the
growth bound on $1/Y$. Each subarc is a union of
at most two pieces from each level and at most two
partial pieces at the last level, splitting at a
fixed end if necessary. Endpoint changes cost $\ls1$
per piece. By spacing, the last partial pieces cost
$\ls N^{1-1/12}$, which is $\ls N\Delta/\sqrt{Y_\Delta}$.
The triangle inequality in $L^2$ proves
\eqref{eq:maxarc}. The supremum is measurable, for
instance by taking limits at the finitely many atoms
and the two moving endpoints.

\begin{proof}[Proof of Theorem~\ref{th:dim}]
Fix a relative error threshold $\eta>0$. For a
dyadic $Q$ restrict $N$ to $[Q,2Q]$. Use a grid of
$\lceil(\log Q)^2\rceil$ equal steps on this interval.
For consecutive grid points $b_1\le N\le b_2$,
\[
      (b_2,2b_1]\subset (N,2N]\subset(b_1,2b_2].
\]
The two outer choices of prime block differ by
$O_F(Q/(\log Q)^2)$ points. By positivity and
\eqref{eq:size}, a discrepancy exceeding $\eta P_F|J|$
in absolute value forces a discrepancy of size
$\gg_{F,\eta} Q |J|/\log Q$ in one of these two blocks,
for all sufficiently large $Q$. Use the actual number
of points in each block for its main term. Splitting
at $2Q$ gives the same conclusion for one of
$O((\log Q)^2)$ fixed prime intervals on the two
dyadic ranges.

Group the possible arc lengths by $\Delta/2<|J|\le\Delta$
for dyadic $\Delta\ge(2Q)^{-u}$. Partition the circle
into intervals of length $\Delta$. If such an exceptional
$J$ meets one cell, it is contained in the circular
neighbourhood of radius $2\Delta$ of every point of
that cell. Apply \eqref{eq:maxarc} to these neighbourhoods,
using the full circle if necessary, with the lists
restricted to the fixed prime intervals. The number of
cells needed for this length is
\[
                 \ll_{F,\eta,\eps}\frac{Q^\eps}
                                   {\Delta Y(Q,1/\Delta)}.
\]
The two dyadic scales change $Y$ by at most a constant.
For $1-y(u)/u<s<1$ the sum of the $s$-th powers of
the lengths is therefore
\[
 \ll_{F,\eta,\eps} Q^{2\eps+u(1-s)-y(u)} ,
\]
using $Y(Q,1/\Delta)\gg Q^{y(u)}$. This is summable
over dyadic $Q$ for small enough $\eps$. Tails of
these covers have arbitrarily small total cost and
hence arbitrarily small maximal diameter. Take the
countable union over $\eta=1/j$, $j\ge1$, to conclude.
\end{proof}

%% file: sieve.tex
\section{Stopping the sieve with a factor already present}\label{sec:sieve}

Use $m\sim M$ for $M\le m<2M$, $d\sim D$ similarly
and $K=MD\asymp N$. In the following forms take
$1\le |h|\le H$, $\sum_h|c_h|^2\le1$ and put
\[
 P(x)=\sum_h c_h e(hx).
\]
We write $A(m,r)$ for a coefficient depending on
$m$ and $r\bmod m$, and $B_1(d,r)$ similarly.
The coefficients are bounded by fixed powers of
$\tau(m),\tau(d)$, respectively. All estimates allow
arbitrary fixed powers. For Type~I take an interval
$I_{m,r\bmod m}$ on $d$ for each such label.
Define
\begin{align*}
 \cA(P)&=\sum_{m\sim M,d\sim D}\sum_{r\in\cR(md)}
       A(m,r)\ind_{I_{m,r\bmod m}}(d)P(r/(md)),\\
 \cB(P)&=\sum_{m\sim M,d\sim D}\sum_{r\in\cR(md)}
       A(m,r) B_1(d,r)P(r/(md)).
\end{align*}

\begin{prop}\label{prop:forms}
With $H,Y$ as in Theorem~\ref{th:energy} we have
\begin{align}
  |\cA(P)|&\ls K/\sqrt Y   &&(1\le M\ll\sqrt K\,Y),\label{eq:I}\\
  |\cB(P)|&\ls K/\sqrt Y   &&(Y\ll M\ll K^{1/3}).\label{eq:II}
\end{align}
\end{prop}

Sections~\ref{sec:bases}--\ref{sec:orders} prove this
proposition. Here we deduce Theorem~\ref{th:energy}.

\subsect{Comparisons}
A comparison of two real quantities, one from each
side in Type~II, costs a logarithm. Rank the two lists
together, ordering ties to implement the comparison.
Expand the indicator of a range of rank differences on
a cycle of size between twice and four times the number
of ranks. The sum of the moduli of the normalised
Fourier coefficients is logarithmic by the geometric
series, and each character separates. All lists have
polynomial length. This works before grouping together
different factorisations on either side. It allows
\eqref{eq:II} to imply \eqref{eq:I} in their common
range. It also permits interval tests on $md$.
A weight of bounded variation on any product can be
handled by partial summation, since a threshold on the
product is another comparison.

\begin{proof}[Deduction of Theorem~\ref{th:energy}]
We need $\abs{\sum wP(x)}\ls N/\sqrt Y$ by duality.
The case of bounded $Y$ follows from \eqref{eq:ls}.
Assume $1<Y$ and $Y^2<z=(2N)^{1/3}$. Use
\eqref{eq:II} directly for $Y\le m_0\le z$. In the
remaining cases $d_0>z$ for $N$ large. Put
\[
        t=m_0\quad(m_0<Y),\qquad t=1\quad(m_0>z).
\]
Write $d_0=uv$ where $u$ contains the full prime powers
in $d_0$ at primes up to $z$. We use the stopping
identity of \cite[(9.3)]{Neighbors} with a height
depending on $t$ and $u$.

\subsect{A product from the small primes}
If $tu\ge Y$, the prime indicator is zero. In the
multiplicative case take the prime factors of $u$ in
decreasing order with repetitions. Stop at the first
product $b'$ with $tb'\ge Y$. Use $b'$ alone as the
short factor if $b'\ge Y$, and $m_0 b'$ otherwise.
In the latter case $t=m_0$ and $m_0 b'<Y^2$. In the
former case $b'\le z$, since a first prime at least
$Y$ suffices by itself and otherwise $b'<Y^2$.

To check the weights put $p=P^-(b')$, using $P^-,P^+$
for the least and greatest prime factors and
$P^-(1)=\infty$, $P^+(1)=1$. With $l=d_0/b'$ the
conditions are
\[
 P^+(b')\le z,\quad tb'/p<Y\le tb',\quad
      \max(\{1\}\cup\{q:q\mid l,\ q\le z\text{ prime}\})\le p.
\]
If the last inequality is strict the weight is
$g(b')g(l)$. In the equality case the common prime
is determined on each side. Fix its exponents $i,j$
in $b',l$ and use
\[
                  g(b'/p^i)\,g(p^{i+j})\,g(l/p^j),
\]
putting the middle factor on the side of $b'$. This
costs a power of $\log N$, including the choices of
$i,j$. The tests above and those in \eqref{eq:list}
are comparisons or one-sided tests. We extend weights
by zero where a parameter is outside its original
domain, also for the bounded variation weight $G$ below. In particular
if $m_0$ is on the long side and $b'$ is short,
the test on $d_0=b'l$ compares $b'$ with endpoints
depending on $m_0,\theta_0,l$. In the other grouping
it compares $l$ with endpoints on the short side.
This gives \eqref{eq:II}.

\subsect{One or two large primes}
Suppose now that $tu<Y$. Since $d_0\gg\sqrt N$ and $u<Y$, we have $v>z$.
Thus $v$ has one or two
prime factors, with repetitions. Two factors are possible
only if $m_0<Y$, since $z^3=2N$.
For the multiplicative weight keep $g(u)$ and use
\[
  g(v)=G(v)+\sum_{\substack{v=pw',\ z<p\le w'\\p\ {\rm prime}}}
                              \{G(p)G(w')-G(v)\},
\]
apart from squares of primes. The correction at squares
costs $\ls\sqrt{HNY}$ since $m_0u<Y$, $\norm P_\infty\ll\sqrt H$
and $\sum_{j<Y}\sqrt{N/j}\ll\sqrt{NY}$. Here
$\rho(k)\ll_F\tau(k)$, by the quadratic root bound
at prime powers and the Chinese remainder theorem,
as in \cite[\S3]{Neighbors}. Since $HY^2\le N$, this
cost is acceptable. For the prime indicator use
\[
       \ind_{u=1}\bigg(1-
       \sum_{\substack{v=pw',\ z<p\le w'\\p\ {\rm prime}}}1\bigg).
\]
In each identity we must still impose $P^-(v)>z$.
Call the terms with $p$ marked, and restrict them
to $m_0<Y$. In the unmarked terms write $w'=v$.

\subsect{Completing the sieve}
For $y=Y/(tu)>1$ use
\begin{align}
 \ind_{P^-(w')>z}
 &=\sum_{\substack{b'\mid w',\ b'<y\\P^+(b')\le z}}\mu(b')
    +\sum_{\substack{b'\mid w',\ P^+(b')\le z\\
                 b'/P^-(b')<y\le b'}}
       \mu(b')\ind_{P^-(w'/b')\ge P^-(b')}.             \label{eq:stop}
\end{align}
Indeed, among the selected primes of a squarefree divisor
in inclusion-exclusion, stop in descending order at the first
product reaching $y$. The remaining choices are subsets of
the strictly smaller primes of $w'/b'$, giving the indicator.

Write $w'=b'j$. In the first sum of \eqref{eq:stop},
$j$ is free and the outer factor is $m_0ub'$ or $m_0upb'$.
It is at most $\sqrt{2N}\,Y$ since $tub'<Y$ and, with
a mark, $t=m_0$ and $p\le\sqrt{2N/(m_0u)}$. All remaining
conditions on $j$ are intervals, after integrating the
bounded variation weights. Use \eqref{eq:I}.

In the second sum take $b'$ as the short factor if
$b'\ge Y$ and $tub'$ otherwise. In the first case
$b'\le\max(z,y^2)=z$ and in the second
$Y\le tub'<Y^2$. The prime $p$, if marked, stays
with $j$. For example, $p\le b'j$ compares $p/j$
with $b'$. The roughness test compares $P^-(j)$
with $P^-(b')$. Every test on $d_0$ compares a product
of factors on the side opposite $m_0$ with an endpoint
on the side of $m_0$, after division by the other
factors of $d_0$ there. The label $\theta_0$ is read
on this latter side by reduction. Use \eqref{eq:II}.

Throughout we split the two sides into dyadic blocks.
The number of ways to form one side from a fixed number
of pieces costs a fixed power of its divisor function.
For a free variable in Type~I we may take the maximum
over its interval separately for each outer label, by
choosing the phases of $A$ separately. All grouping
and comparisons preserve the same $P$. This finishes
the deduction.
\end{proof}

%% file: bases.tex
\section{Bases and the second column}\label{sec:bases}

We state what we use from \cite[\S\S2, 3, 5, 6]{Neighbors}.
For an integral binary quadratic form $Q=[A_0,B_0,C_0]$
write $\br vz=Q(v+z)-Q(v)-Q(z)$. A basis is a matrix
$\gamma=(v,z)\in\SL_2(\Z)$. The letter $z$ in a basis
denotes its second column.

\subsect{Representatives}
For $d\sim D$ and $n_0\in\cR(d)$ use
\begin{equation}\label{eq:basis}
 d=Q(v),\qquad \br vz=2an_0+b,\qquad Q(z)=aF(n_0)/d .
\end{equation}
By \cite[Lemma~2.1]{Neighbors} there is a fixed finite
list of forms of discriminant $\Delta_F$, with nonnegative
Lipschitz weights $\omega_Q(v)$ on the direction of $v$,
giving total weight one on such representations.
There are $O_F(1)$ representatives on the supports, with
$v=(t,u)^t$ satisfying
\begin{equation}\label{eq:slope}
       u\asymp\sqrt D,\qquad |t|\ll\sqrt D,\qquad
           z_2/u=an_0/d+O_F(1/D).
\end{equation}
On the support, the tests for an integral basis with
$d=Q(v)\sim D$ to give such a representative are
\begin{equation}\label{eq:finite}
 \br vz\equiv b\bmod 2a,\qquad Q(z)\equiv0\bmod a,\qquad
                        0<z_2/u<a .
\end{equation}
These statements about the chart are for sufficiently
large $D$, which holds in our uses. Indeed the first two
conditions give integrality and divisibility by the
discriminant identity, and a failure of the last test to
detect $0\le n_0<d$ would force $d\mid F(i)$ for some
bounded $i$ by \eqref{eq:slope}, using the same calculation
for any lift. A matrix and a form recover $d,n_0$.

\subsect{Lifts}
Use the projective line $\PP_k$ of primitive pairs
modulo $k$ up to unit multiples, and the set
$\cY_k(Q)$ of directions on which $Q$ vanishes modulo $k$.
The line has size $k\prod_{p\mid k}(1+1/p)$ and
$|\cY_k(Q)|\ll_F\tau(k)$ by the two affine charts
at each prime power. At level one take a single point.
Write $L_m(\phi;Y)=0$ except on affine points
$Y=(y:1)$ with $a\mid y$, where we put
\[
           L_m(\phi;Y)=\phi(y/(am)),\qquad Y\in\PP_{am}
\]
for a function $\phi$ on the circle. Let
$P_\beta(x)=P(x+\beta)$. Then
\begin{align}
  \sum_{\substack{r\in\cR(md)\\r\equiv n_0\bmod d}}
                       A(m,r) P(r/(md))
    =\sum_{\xi\in\cY_{am}(Q)}
          A^*(m,\xi)L_m(P_{n_0/(md)};\gamma^{-1}\cdot\xi).
                                                            \label{eq:lift}
\end{align}
Here $A^*$ reads $A$ at a label determined by $m,Q,\xi$
alone, and is zero for unused directions.

For clarity, the possible lifts are $n_0+dj$, $j\bmod m$.
For $w=z+ajv$ we have $Q(w)=a F(n_0+dj)/d$.
Thus the direction of $w$ has to be in $\cY_{am}$.
Its inverse image under $\gamma$ is $(aj:1)$, determining
$j\bmod m$. Furthermore
\[
 A_0 v_1w_1+B_0v_2w_1+C_0v_2w_2+(B_0-b)/2
             =(\br vw-b)/2=a(n_0+dj).
\]
Modulo $am$ the left side depends only on the direction
of $w$. Replacing $(v,w)$ modulo $am$ by
$(s^{-1}v+t'w,sw)$ with $s$ a unit adds $t'sQ(w)$.
This proves the label rule of \cite[Lemma~3.1]{Neighbors},
including when $(a,m)>1$ or $(m,d)>1$.

\subsect{The cut}
Choose an integer $2\le R\le c_F\sqrt D$ with $c_F$
small. Use the neighbours $i/l<z_2/u<j_0/w$ in the
Farey sequence of order $R$ in $[0,a]$ and write
\[
    \gamma=g\delta,\qquad
    \delta=\begin{pmatrix}l&i\\w&j_0\end{pmatrix},\qquad
             l j_0-i w=1,\quad l+w>R.
\]
We use $g$ for a matrix locally. Both entries of the
bottom row of $g$ are positive. Conversely this positivity
puts the slope of the product strictly between those
neighbours. In particular the product recovers the pair.

Separate $l\le w$ and $l>w$ and use dyadic ranges
$P_0\le\min(l,w)<2P_0$. By \cite[Lemma~5.1]{Neighbors},
each part uses families $\cG,\cD$ with
\begin{equation}\label{eq:families}
  |\cG|\ll G_0=D/(P_0R),\qquad |\cD|\ll P_0^2 .
\end{equation}
There are $O_F(1)$ choices of $\delta$ for a given pole
$l/w$. In the first range the columns of $g$ have
lengths $\ll\sqrt D/P_0,\sqrt D/R$, respectively, with
the bounds interchanged in the second. In an exact
sum apply the first two tests in \eqref{eq:finite},
the restriction on $Q(v)$ and the weight $\omega_Q(v)$
to the product family. The chart is automatic. At
fixed $g$ the weight has bounded variation in the
order of $l/w$, since the direction of $g(l,w)^t$
moves monotonically on the upper semicircle.

For $s=1,2$ and $s$ indices
$m_i\sim M,\ \xi_i\in\cY_{am_i},\ Y_i\in\PP_{am_i}$
write
\[
 \nu_s=\#\{g\in\cG:g^{-1}\cdot\xi_i=Y_i\ (1\le i\le s)\}.
\]
Summing over all the indices, \cite[Lemma~6.1]{Neighbors}
gives
\begin{equation}\label{eq:visits}
            \sum\nu_s\ls M^s G_0,\qquad
            \sum\nu_s^2\ls M^s G_0+G_0^2.
\end{equation}
In the second estimate, a pair $g,g'$ fixes the integer
resultant of $Q$ and $v\mapsto\det(v,g'g^{-1}v)$.
Each $am_i$ divides this resultant in a collision.
If it vanishes, the possible ratios $g'g^{-1}$ are
controlled by units of the quadratic field.

%% file: small.tex
\section{Equal fractions and the small factors}\label{sec:small}

For $M\le Y$ the first bound of
\cite[Proposition~4.1]{Neighbors}, summed with
$\sum|c_h|\ll\sqrt H$, gives
\begin{equation}\label{eq:first}
       |\cA(P)|/K\ls\sqrt H\,(M^2 K^{-1/4}+MH/K).
\end{equation}
For Type~II let
\[
  U(d,n_0)=\sum_{m\sim M}
       \sum_{\substack{r\in\cR(md)\\r\equiv n_0\bmod d}}
                                  A(m,r) P(r/(md)),
  \qquad
  E_2=\frac1{DM^2}\sum_{d\sim D,\ n_0\in\cR(d)}
                                      |U(d,n_0)|^2.
\]
We have $|\cB(P)|/K\ls\sqrt{E_2}$ by Cauchy's inequality.
Both estimates below also hold with $A$ depending
on $h$ inside the frequency sum under the same pointwise
bound.

The equality that survives both calculations satisfies
\begin{equation}\label{eq:equal}
 \sum_{\substack{m,m'\sim M,\ h,h'\\ h/m=h'/m'}}|c_h c_{h'}|\ls M.
\end{equation}
For fixed $h,m$ we have $m/(m,h)\mid m'$, with $h'$
then determined. Use $2|c_h c_{h'}|\le |c_h|^2+|c_{h'}|^2$
and $\sum_{m\sim M}(m,h)\ll M\tau(|h|)$.

\subsect{Completion in one entry}
We use
\begin{equation}\label{eq:kloo}
             E_2\ls H^3/K^2+M^{-1}+H M^2D^{-1/4}
              \qquad (Y\ll M\le K^{7/96}).
\end{equation}
Here are the changes in the proof of
\cite[(4.5)]{Neighbors}. Choose one representative
per $d,n_0$, separating the finitely many forms.
In \eqref{eq:lift} replace $e_{md}(hn_0)$ by
$e_{aum}(h z_2)$ using \eqref{eq:slope}. The error
in $U$ is $\ls M H^{3/2}/K$. Enlarge the nonnegative
sum of squares, before expansion, to all primitive
columns $(t,u)^t$ in the bounds of \eqref{eq:slope}
and all $a$ completions in $0<z_2/u<a$.

For a pair of indices set
\[
  l_0=\lcm(m,m'),\qquad A_1=a l_0,\qquad
                   c_0=h\,l_0/m-h'\,l_0/m'.
\]
For $c_0=0$ use \eqref{eq:equal} and the count $O_F(D)$
of bases. Otherwise fix the directions $\xi,\xi'$.
Affineness of the two inverse images depends only on
the first column. If both are affine, translating the
second column by $jv$ subtracts $j$ from both affine
coordinates $y,y'$. The two tests modulo $a$ select one
of the completions when the reductions of $\xi,\xi'$
modulo $a$ agree, and none otherwise. The phase uses
$z_2+uy\bmod aum$ and its primed version, invariant
under every such translation.

Write $u=u_0 U_0$ with $u_0$ the part supported on the
primes of $A_1$. On each class of $t\bmod A_1u_0$
choose $z_2$ in a fixed class there lifting
$\ov t\bmod u_0$, with $z_2=\ov t\bmod U_0$.
Here and in the next display bars on residues denote
inverses. Then $z_1=(t z_2-1)/u$ is fixed modulo $A_1$.
Up to a constant phase the remaining sum over $t$
has phase
\[
             e_{U_0}(c_0\ov{A_1u_0}\,\ov t).
\]
The case $U_0=1$ has phase one. Completion and the
Weil bound for Kloosterman sums give
$\ls\sqrt{U_0(U_0,c_0)}$, as in
\cite[(4.6)--(4.7)]{Neighbors}. Summing over the
classes and $u$ gives $\ls A_1D^{3/4}$, since
$\sum_{U_0\le Z}(U_0,c_0)^{1/2}\le Z\tau(|c_0|)$
and the sum of $u_0^{-1/2}$ over integers supported
on the primes of $A_1$ is $\ls1$. Thus each pair costs
$\ls M^2D^{3/4}$. The moduli cost $O(M^2)$ and the two
frequency sums $O(H)$, proving \eqref{eq:kloo}.

\subsect{A kernel on a product of two lines}
We next prove
\begin{equation}\label{eq:mid}
 E_2\ls M^{-1}+H(1+H/M)^{10}(M^2/D)^{1/4}
                \qquad(K^{7/96}\le M\le K^{1/5}).
\end{equation}
We use the following form of the kernel estimate of
Grimmelt and Merikoski \cite[Theorem~1.1]{GK}.
For $\Gamma=\SL_2(\Z)$ acting on a finite set via a
congruence quotient with $-I$ acting trivially, define
\[
 \cR_Z(x)=\sum_{\substack{\gamma\in\Gamma\\\norm\gamma\le C Z}}
       \frac{\langle\gamma |x|,|x|\rangle}{\norm\gamma}.
\]
Here the norm is Frobenius, $C$ is a sufficiently large
fixed constant, the inner product uses counting measure
and is linear in its first argument, and the absolute
values of vectors are entrywise. Let $\Pi$ project onto
the invariant vectors. Take a smooth weight $f$ supported
on $\norm{\gamma}\asymp\sqrt D$ whose derivatives through
order ten in the entries scaled by $\sqrt D$ are bounded
by $C_f$, including order zero. Then for $Z_1,Z_2\ge1$,
\begin{multline}\label{eq:gm}
 \abs{\sum_{\gamma\in\Gamma}f(\gamma)\langle\gamma x,y\rangle
            -\langle\Pi x,y\rangle\int_{\SL_2(\R)}f(g)\dd g}\\
 \ls C_f\sqrt D\,(1+D/(Z_1Z_2))^{1/4}
                     \sqrt{\cR_{Z_1}(x)\cR_{Z_2}(y)}.
\end{multline}
Haar measure gives $\Gamma$ covolume one. This is
\cite[(A.3), case 1]{Triangle}, which gives the passage
to a finite action by embedding each orbit in the
regular action. The two return bounds we need are
\cite[(B.1)--(B.2)]{Triangle},
\begin{equation}\label{eq:returns}
 \cR_1(x)\ll\norm x_2^2,\qquad
 \sum_{m,m'\sim M}\cR_{M^2}(y^0_m\otimes y^0_{m'})\ls M^2,
                   \qquad y^0_m=\ind_{\cY_{am}(Q)} .
\end{equation}
For the latter bound a return of two isotropic points
forces $m,m'$ to divide the resultant of $Q,Q\circ\gamma$.
If this vanishes then $Q\circ\gamma=\pm Q$, and through
norm $Z$ there are only $O_F(\log(2Z))$ such matrices.
Otherwise use the divisor bound and $O(Z^2)$ matrices.
The return weight $1/\norm\gamma$ gives \eqref{eq:returns}.
\subsect{Keeping the exact phase}
Choose a nonnegative smooth function $f_0$ of compact
support in $(1,4)$ with $\sum_{j\in\Z} f_0(t+j)=1$.
For $(v,z)$ in the real group put
\[
           d=Q(v),\qquad t_0=\frac{\br vz-b}{2ad}
                                  \quad(d>0).
\]
Choose a nonnegative smooth compactly supported weight
$\psi(v/\sqrt D)$ on $Q(v)\asymp D$ equal to one for
all chosen representatives. With point masses denoted
by $\delta_Y$ put
\[
 x_{m,h}=\sum_{j\bmod m}e_m(hj)\delta_{(aj:1)}
         \quad\text{on }\PP_{am},\qquad
 y_m(\xi)=\ov{A^*(m,\xi)}\,y^0_m(\xi).
\]
The term in \eqref{eq:lift} for frequency $h$, without
$c_h$, is
\begin{equation}\label{eq:matrix}
          e((h/m)t_0)\langle\gamma x_{m,h},y_m\rangle .
\end{equation}
This expression is unchanged by $z\mapsto z+ajv$,
since $t_0$ increases by $j$ and the affine coordinate
of each inverse image decreases by $aj$.

For each $d,n_0$ choose one basis as before. Its
translates by these shifts have total weight one
under $\psi f_0(t_0)$ and the translated families are
disjoint for distinct $d,n_0$ with the same $Q$.
Consequently we can extend the nonnegative sum of
squares to all integral bases with that weight. We
drop the tests \eqref{eq:finite} in this extension.
The summand is defined everywhere by \eqref{eq:matrix}
on the support, even when a basis no longer represents
a root.

On expanding the square use \eqref{eq:gm} with
$x=x_{m,h}\otimes\ov{x_{m',h'}}$,
$y=y_m\otimes\ov{y_{m'}}$, $Z_1=1,Z_2=M^2$ and
\[
       f(v,z)=\psi(v/\sqrt D) f_0(t_0)
                                  e((h/m-h'/m')t_0).
\]
Here $y_m$ can also carry the index $h$ if the
coefficients do. The action is diagonal and factors
through reduction modulo $a\lcm(m,m')$, with $-I$
acting trivially. The support has $|v|\asymp\sqrt D$
and $|z|\ll\sqrt D$ by solving the linear system
$\br vz=2at_0d+b$, $\det(v,z)=1$ for $z$.
The determinant of the system has modulus $2d$. An extra smooth cutoff
on $z/\sqrt D$ equal to one there gives an extension
to the four entries with $C_f\ll_F(1+H/M)^{10}$.
By \eqref{eq:returns} the sums over $m,m'$ of the
two returns are respectively $\ls M^4$ and $\ls M^2$,
since $\norm{x_{m,h}}_2^2=m$. Hence by Cauchy's
inequality the error summed over moduli and frequencies is
\[
           \ls H(1+H/M)^{10}\sqrt D\, M^3(1+D/M^2)^{1/4}.
\]

The projection vanishes unless $h/m-h'/m'$ is an
integer. Indeed the upper unipotent of parameter $a$
multiplies $x$ by $e(-h/m+h'/m')$. At fixed $v$ the
remaining Haar measure is proportional to $\dd t_0$,
by invariance under translation along the first column.
The integer Fourier coefficients of $f_0$ vanish except
at zero. Thus only $h/m=h'/m'$ contributes. The integral
is $O_F(D)$, since in coordinates $v,z=z_*(v)+s v$
Haar measure is a constant times $\dd v\,\dd s$.
The projected coefficient is $\ls1$, by averaging
over the finite group the matrix coefficients, each
$\ls1$ by the supports of the outputs.
By \eqref{eq:equal} the main term is $\ls DM$.
Dividing by $DM^2$ and using $D\ge M^2$ gives
\eqref{eq:mid}.

%% file: poles.tex
\section{Truncation and the cost of a repeated pole}\label{sec:poles}

We now have $M\ge K^{1/5}$ in Type~II and
$M\gg K^{1/3}$ in Type~I. The bound
$\norm P_\infty\ll\sqrt H$ would be expensive when a
pole occurs several times in a complete moment.

\subsect{Truncate on the original list}
Project $P$ pointwise onto the closed complex disc
of radius $\sqrt Y$ about zero, then subtract the mean.
Call the resulting function $\Psi$. Since $\int P=0$ and
$\int |P|^2\le1$,
\begin{equation}\label{eq:clip}
     |P(t)-\Psi(t)|\le (|P(t)|^2+1)/\sqrt Y .
\end{equation}
By \eqref{eq:dual} the cost of this replacement in
either original sum is $\ls K/\sqrt Y$. Indeed the
magnitudes of the weights at each root before summing
over factorisations are $\ls1$. Lemma~\ref{lem:space}
only uses that fact and a divisor bound for the
multiplicities. It applies also with $k\asymp K$ and
arbitrary weights on the two factors, by splitting into
a bounded number of dyadic intervals.

Projection is $1$-Lipschitz. Thus $\norm{\Psi}_2\le1$,
$\norm{\Psi'}_2\ll H$ and the Lipschitz constant is
$O(H^{3/2})$, by the corresponding bounds on $P$.
First replace the argument $j/m+n_0/(md)$ by $j/m$
in every lift at cost $\ls K H^{3/2}/M$. Then take
$\Phi$ to be the Fourier series of $\Psi$ cut at $K^{10}$.
By Cauchy's inequality the uniform error is
$O(H K^{-5})$. We have
\begin{equation}\label{eq:clipbounds}
 \wh \Phi(0)=0,\quad \norm{\Phi}_2\le1,\quad
 \norm{\Phi}_\infty\ll\sqrt{L_0},\quad
 \norm{\wh \Phi}_1\ll\sqrt H,\qquad L_0=\min(H,Y).
\end{equation}
For the last estimate use the $L^2$ norm of $\Psi$ up
to frequency $H$ and of its derivative above $H$.
For $H\le Y$ we can simply use $P$ itself and omit
the projection and the Fourier cutoff.

\subsect{Complete sums}
Use a part of the cut in Section~\ref{sec:bases}.
For $s=1,2$ and the indices of \eqref{eq:visits}
put
\[
  W_S=P_0^{-2}\sum_{\delta\in S}a_\delta
            \prod_{i=1}^s L_{m_i}(\Phi;\delta^{-1}\cdot Y_i)
                   \qquad(S\subset\cD).
\]
We allow conjugation in the second coordinate.
The coefficients have modulus at most one and may
depend on $m_i,\xi_i$ but are independent of the $Y_i$.

\begin{lem}\label{lem:moment}
For $j=1,2,3$ and $|S|\le\sigma P_0^2$ we have
\begin{align}
  M^{-s}\sum |W_S|^{2j}\ls
   M^{s/2} H^{js}\sigma^{2j}
   +M^s \sum_{v=1}^j \sigma^v P_0^{2v-4j} L_0^{s(j-v)} . \label{eq:moment}
\end{align}
The sum runs over the full $s$ indices in \eqref{eq:visits}.
\end{lem}
\begin{proof}
Expand the power, fix the $2j$ matrices, and consider
one coordinate. In the affine chart at a good prime,
\begin{equation}\label{eq:mob}
    \delta^{-1}\cdot y
      =\frac{j_0 y-i}{l-wy}
      =-\frac{j_0}{w}+\frac1{w(l-wy)} .
\end{equation}
Expand the $\Phi$ and their conjugates in Fourier series.
At each rational pole $l/w$ add the frequencies there
with the signs from conjugation.

Suppose first that some signed total is nonzero.
For fixed frequencies take the product $E$ of $a$,
the $w$'s, the nonzero determinants $lw'-l'w$
and the nonzero signed totals. Its size is polynomial
in $K$. At a prime $p\parallel m$ with $p\nmid E$
the Chinese remainder theorem multiplies all frequencies
in the coordinate by the same nonzero scalar modulo $p$.
Different rational poles remain distinct. Equal ones
have identical $l,w$ since they are reduced and
positive. Hence at least one simple pole survives
in the combined rational function. The Weil bound
for an additive rational phase gives $O_j(\sqrt p)$,
as in \cite[Lemma~7]{DM}. A simple pole rules out
a function of the form $f^p-f+\mathrm{constant}$.
All points sent to infinity are excluded even at
cancelled poles, and the input at infinity costs
at most one. The test $a\mid y$ at the output only
concerns primes dividing $a$.

At the other prime powers use the size of the line.
Let $m_2$ be the product of $p^i\parallel m$, $i\ge2$,
and $m_1$ the product of $p\parallel m$ dividing $E$.
The complete sum in one projective point has modulus
$\ls\sqrt{m m_2m_1}$. On summing over $m,\xi$ this costs
\[
 \ls M^{3/2}
   \sum_{\substack{f\le2M\\f\ {\rm powerful}}} f^{-1/2}
                \sum_{b'\mid |E|}(b')^{-1/2}\ls M^{3/2}.
\]
Indeed there are $O(M/(m_2m_1))$ multiples and each
powerful integer is a product of a square and a cube.
Now \eqref{eq:clipbounds} bounds the sum of absolute
Fourier weights in this coordinate by $O_j(H^j)$.

Suppose next that every total is zero. At each pole
we must sum the frequencies together before taking
absolute values. The first columns at the pole are
identical. The second columns differ by integral
multiples of that column. Thus their inverse images
are translates of the same affine coordinate on the
common domain, even at prime powers dividing $a$.
The tests defining this domain are independent of
the frequencies. If the pole occurs $b_1$ times, the
sum with total zero is the constant Fourier coefficient
of a product of $b_1$ translates of $\Phi$ or $\ov{\Phi}$.
The translations may depend on $m$. For $b_1=1$
the coefficient vanishes. Otherwise bound two factors
in $L^2$ and the rest in supremum norm to get
$O_j(L_0^{(b_1-2)/2})$. With $v$ distinct poles
the cost for this coordinate including $m,\xi,Y_i$
is therefore $\ls M^2 L_0^{j-v}$, and $v\le j$.

For a fixed matrix tuple and fixed $m_i,\xi_i$ remove
the coefficients $a_\delta$ by absolute values outside
the complete sums. These sums separate even if
$m_1,m_2$ as coordinate moduli share primes. Use
$(u+v')^s\ll_s u^s+(v')^s$ for the two bounds just
obtained. For the first power allow $|S|^{2j}$ tuples.
For the second there are $O_{F,j}(|S|^v)$ tuples,
since each pole has bounded multiplicity in $\cD$.
Multiplication by $M^{-s}P_0^{-4j}$ gives \eqref{eq:moment}.
\end{proof}

\subsect{An extension for bounded frequency weights}
When $H\le Y$ we will need to vary the coefficients
inside the moment. Replace each $\Phi$ by
$H^{-1/2}\sum_{1\le |h|\le H}e(ht)$ in the definition
of $W_S$ and allow $a_\delta$ to depend also on all
$s$ frequencies of its summand. In this case
\eqref{eq:moment} still holds with $L_0=H$.
Indeed we can bound the coefficients by one after
fixing all the frequencies. In a coordinate where
every signed total vanishes, one frequency per pole
is determined. The cost in frequency after normalisation
is $O_j(H^{j-v})$ instead of $O_j(H^j)$. In the
other coordinates the bound with $E$ is uniform for
the fixed tuple of frequencies. Multiplying the
bounds and counting tuples as above proves the extension.

%% file: orders.tex
\section{Choosing the order of the Farey cut}\label{sec:orders}

For $s=1,2$ and $W\ge0$ on the $s$ indices, H\"older's
inequality gives
\begin{equation}\label{eq:holder}
 \sum\nu_s W\le
  (\sum\nu_s)^{1-1/j}(\sum\nu_s^2)^{1/(2j)}
                                     (\sum W^{2j})^{1/(2j)} .
\end{equation}
Omit the first factor for $j=1$.
We estimate the contributions divided by $K$, after
the replacements in Section~\ref{sec:poles}.

\subsect{Two coefficients}
For Type~II choose one representative per $d,n_0$.
There are $O_F(G_0P_0^2)$ representatives on the
part of the cut for a given $Q$. Remove $B_1$ by
Cauchy's inequality, at cost $\ls G_0P_0^2$ in
the square. Before expansion enlarge the sum of
squares to
\begin{equation}\label{eq:enlarge}
 \sum_{g\in\cG,\delta\in\cD}
 \abs{\sum_{m\sim M,\xi\in\cY_{am}} A^*(m,\xi)
      L_m(\Phi;\delta^{-1}g^{-1}\cdot\xi)}^2.
\end{equation}
Expanding and summing over $\delta$ bounds this
by $\ls P_0^2\sum\nu_2 |W_\cD|$ with conjugation
in the second coordinate. Use \eqref{eq:holder},
\eqref{eq:visits} and \eqref{eq:moment}. Since
$M G_0 P_0^2=KP_0/R$, the relative contribution is
\begin{equation}\label{eq:costII}
 \ls\frac{P_0}R\left\{(P_0R/D+M^{-2})
  \left(M H^{2j}+M^2\sum_{v=1}^j P_0^{2v-4j}L_0^{2(j-v)}\right)
                                                    \right\}^{1/(4j)} .
\end{equation}

\subsect{Two parameters in a quadratic cut}
For Type~I we retain the exact interval on $d$
and use all representatives with their weights.
Fix the classes of $g,\delta$ modulo $2a$, so the
first two tests of \eqref{eq:finite} are fixed.
Our orders will satisfy $R^4=o(D)$. For given $g$
choose any $v_0=g(l_0,w_0)^t$ on the part with
$Q(v_0)\sim D$, omitting $g$ if there is none.
For $v=g(l,w)^t$ we have
\begin{equation}\label{eq:polar}
  Q(v)=\left(\frac{\br v{v_0}}{2\sqrt{Q(v_0)}}\right)^2
                  -\frac{\Delta_F\det(v,v_0)^2}{4Q(v_0)} .
\end{equation}
The determinant is $lw_0-l_0 w=O(R^2)$, so the
second term is $o(1)$ for either sign of $\Delta_F$.
Put the endpoints of every interval test on the
integer $Q(v)$ at half-integers. We can now omit
the second term exactly. An upper threshold on
the square of a real linear form in $l,w$ gives
a strip, a difference of two half-planes.

On $k_0$ points the half-planes produce $O((k_0+1)^2)$
distinct subsets. Indeed after normalising a positive
threshold to one the points give $k_0$ lines in the
plane of the two coefficients. Use the arrangement
of these lines, allowing complements and strict
inequalities. We follow the approximation by finite
families of \cite[Lemma~7.2]{Neighbors} with this
smaller count of subsets and an earlier stop.

At each dyadic level $J_0$ up to the first level
$\ge Y$ take a maximal collection of subsets induced
by half-planes with pairwise symmetric differences of
size greater than $P_0^2/J_0$. Its size is $\ls J_0^2$.
Indeed a sample of $O_F(J_0\log K)$ independent points
from $\cD$, with replacement, has positive probability
of meeting every such difference, by the polynomial
bound on the number of pairs. Apply the same count
of subsets to the sample. Link each set to one at
the previous level differing on at most $2P_0^2/J_0$
points, by maximality. At the first level start
from the empty set, with $O_F(P_0^2)$ points in
each difference.

Each $W_S$ for a half-plane is a sum of signed
increments on a path of links and a remainder
$\ll_F\sqrt{L_0}/Y$ by \eqref{eq:clipbounds}.
At one level bound the $2j$-th power of the maximum
of the increments by the sum of their $2j$-th powers.
Apply \eqref{eq:moment} with $\sigma\ll 1/J_0$ and
$s=1$. The first term gains a factor $J_0^{2-2j}$,
and the term with $v$ poles a factor $J_0^{2-v}$.
Use the triangle inequality over the levels.
The same proof allows an additional maximum over
prefixes in the order of the poles. Expand a prefix
in Fourier series on the cycle of ranks as in
Section~\ref{sec:sieve}. At centred frequency $k_1$
the coefficient is $O((1+|k_1|)^{-1})$ uniformly
in the prefix. The character of the rank is just
an extra factor in $a_\delta$. Sum the majorants
over $k_1$.

It follows by partial summation that we can retain
$\omega_Q(v)$ and take the maximum over the intervals
before collecting equal indices $m,\xi,Y_1$.
The remainder costs $\ls\sqrt{L_0}/Y\le1/\sqrt Y$
in relative terms. The parts with $P_0<R/Y$ admit
the same bound directly by \eqref{eq:families}.
On the remaining parts apply \eqref{eq:holder}
to $P_0^2\sum\nu_1 W$ with $W$ the majorant from
the links. After division by $K$ we obtain
\begin{equation}\label{eq:costI}
 \ls\frac{P_0}R\left\{(P_0R/D+M^{-1})
 \left(\sqrt M H^j+M\sum_{v=1}^j
        P_0^{2v-4j} L_0^{j-v}Y^{\max(0,2-v)}\right)\right\}^{1/(2j)} .
\end{equation}
\begin{proof}[Proof of Proposition~\ref{prop:forms}]
We may assume $Y$ sufficiently large. Use
\begin{equation}\label{eq:constraints}
  Y\le N^{1/28},\qquad H Y\le N^{1/12},\qquad
                  H^{12}Y^{24}\le N .
\end{equation}
For $M\le Y$ use \eqref{eq:first}. For
$Y\ll M\ll K^{1/3}$ use Type~II for either estimate.
Up to $M=K^{7/96}$ the off-diagonal term of
\eqref{eq:kloo} multiplied by $Y$ is
$\ll K^{1/12+(9\cdot7/96-1)/4}=K^{-1/384}$.
In \eqref{eq:mid} the corresponding bound is
\[
  \ll K^{1/12}\big(1+K^{1/12}/M\big)^{10}
                             (M^3/K)^{1/4}\ll K^{-1/128},
\]
by checking the two endpoints. The equal fractions
cost $\ls1/Y$ in $E_2$ as needed.

For the other terms take the following orders, rounded
to comparable integers. All satisfy $R=o(\sqrt D)$,
and $R^4=o(D)$ for Type~I by \eqref{eq:constraints}.
The cost $H^{3/2}/M$ incurred in Section~\ref{sec:poles}
is $\ll1/\sqrt Y$ throughout since $M\gg K^{1/5}$.
\[
 \begin{array}{clcc}
 \toprule
        &\text{Range}&j&R\\ \midrule
 \mathrm{II}& K^{1/5}\le M\le K^{1/3}/Y&1&Y\\
 \mathrm{II}& K^{1/3}/Y\le M\ll K^{1/3}&2&Y^2\\
 \mathrm I &K^{1/3}\ll M\ll\sqrt K\,Y,\quad H\le N^{1/68}
                                           &3&Y^{5/4}\\
 \mathrm I &K^{1/3}\ll M\ll\sqrt K\,Y,\quad H\ge N^{1/68}
                                           &2&Y^2\\
 \bottomrule
 \end{array}
\]

In \eqref{eq:costII} take $P_0=R$ since every term is
nondecreasing after taking the power $4j$. The largest
pole term has $v=j$ since $R\gg L_0$. Multiplying that
power by $Y^{2j}$ leaves four quantities to bound,
\[
 \frac M D H^{2j}Y^{4j},\qquad \frac{(HY)^{2j}}M,\qquad
         \frac{M^2}D Y^{4j-2j^2},\qquad Y^{2j-2j^2}.
\]
For $j=1$ the first three are $\ll K^{-1/3}(HY)^2$,
$\ll K^{1/6-1/5}$ and $\ll Y^{-1}$ respectively.
For $j=2$ use $H^4Y^8\le N^{1/3}$ and $M^2\ll D$.
In particular $(HY)^4/M\ll K^{-1/3}H^4Y^5\ll1$.

For \eqref{eq:costI} take the power $2j$ and multiply by
$Y^j$. The two terms from $\sqrt M H^j$ are bounded by
\[
         K^{-1/4}H^j Y^{j+3/2}R^2,\qquad
                       K^{-1/6}(HY)^j
\]
up to constants. For $j=3$ we have
$H^{12}Y^{28}\le N$, $H^2\le Y$ and
$HY\le N^{3/68}$. For $j=2$ we have
$H^8Y^{30}\le N$ and \eqref{eq:constraints}.
These follow directly from the definition of $Y$
and give $O(1)$ in both cases.

For the pole terms put $q_0=R/P_0\in[1,Y]$.
The terms with $v=j$ at $P_0=R$ are
\[
       \frac M D Y^j R^{2-2j}\ll1,\qquad
                  Y^j R^{-2j}\ll 1/Y
\]
since $M/D\ll Y^2$. For general $v,P_0$ multiply
the second expression by
\[
              \left(\frac{q_0^2 L_0}{R^2}\right)^{j-v}
                               Y^{\max(0,2-v)}
\]
and the first by the same factor divided by $q_0$.
Here $Y^2 L_0\ll R^2$ in either row. The displayed
factor is $O(Y)$, and after division by $q_0$ it
is $O(1)$, as is seen for $v<j$ by taking $q_0=Y$.
This proves both estimates after summing the parts.
\end{proof}

\subsect{A norm to be used with moving endpoints}
Take $N^{1/68}\le W\le N^{1/38}$,
$L=Y(N,W)$ and $1\le H\le W$. Then $H\le W\le L$.
For frequencies in $H/2<|h|\le H$, allow a different
$A_h$ for each $h$, normalised by $1/\sqrt H$ outside
the coefficient. The estimates just proved hold with
$Y$ replaced by $L$. In Type~II they give
\begin{equation}\label{eq:longnorm}
        \sum_{d\sim D,\ n_0\in\cR(d)}
                            |U(d,n_0)|^2\ls M^2D/L
\end{equation}
with
\[
 U(d,n_0)=H^{-1/2}\sum_{H/2<|h|\le H}\sum_{m\sim M}
 \sum_{\substack{r\in\cR(md)\\r\equiv n_0\bmod d}}
                                  A_h(m,r)e_{md}(hr).
\]
Indeed for the small
factors we estimated this norm directly. In the Farey
cut no truncation of the test polynomial is needed.
The phase replacement costs $\ls H^{3/2}$ per
$d,n_0$ by direct counting. Use the extension of
Lemma~\ref{lem:moment} and bound $H$ by $W$ and
$L_0$ by $L$. The estimate for the sum of squares in
\eqref{eq:enlarge} gives \eqref{eq:longnorm} directly,
since the factor $G_0P_0^2$ for the first Cauchy
norm can be replaced by $D$ throughout
\eqref{eq:costII} at the cost of replacing $P_0/R$
by $(P_0/R)^{1/2}$. With this latter prefactor the
terms with $v<j$ require an additional check given below.
Put the new prefactor inside the power $4j$.
The term from $M H^{2j}$ and those with $v=j$ are
still nondecreasing in $P_0$. For $j=2,v=1$ the
two terms after multiplication by $L^4$ are
\[
  \frac{M^2}{D}\frac{L^4 H^2}{R^3P_0},
                         \qquad \frac{L^4 H^2}{R^4P_0^2},
\]
both $O(1)$ by $R\asymp L^2$, $H\le L$,
$P_0\ge1$ and $M^2\ll D$.

%% file: moving.tex
\section{Phases of moving endpoints}\label{sec:moving}

Let $X^{34/35}\le N\le X^{38/37}$ and put
\begin{equation}\label{eq:WL}
  A_*= \max(1,N/X),\qquad W=N^{1/68} A_*^{15/34},\qquad
       L=Y(N,W)=W^2/A_*=N^{1/34}A_*^{-2/17}.
\end{equation}
Then $N^{1/68}\le W\le N^{1/38}$, as is needed in
\eqref{eq:longnorm}. We now allow the losses in $\ls$
to be powers $X^\eps$.

\begin{lem}\label{lem:move}
Use the lists of \eqref{eq:list}. For each triple
take $U_*$ of one of the following forms, with the
same choice of form on the whole list,
\begin{equation}\label{eq:twoends}
           U(m_0,\theta_0),\qquad k\,u(m_0,\theta_0).
\end{equation}
Suppose $U_*\ll X$ in absolute value. Put
$T=1+HX/N$, taking $T=1$ when $U_*=0$ identically.
For $1\le H\le W$ and $|a_h|\le1$,
\begin{equation}\label{eq:move}
 \abs{\sum_{H/2<|h|\le H} a_h
              \sum w e\big(h(r-U_*)/k\big)}
                        \ls N\sqrt{HT/L}.
\end{equation}
\end{lem}
\begin{proof}
The zero case follows from Theorem~\ref{th:energy}
and Cauchy's inequality. In the other cases use
Section~\ref{sec:sieve} at stopping height $L$,
dividing the frequency sum by $\sqrt H$. The error
for the squares is $\ls\sqrt{HNL}$ as before.
The aim is the previous bound $N/\sqrt L$
multiplied by $\sqrt T$.

\subsect{One parameter for Type II}
Before grouping the data into the factors $m,d$
write
\[
  \frac{U(m_0,\theta_0)}{k}
       =\frac XN\frac N{MD}\frac M m\frac D d
                                    \frac{U(m_0,\theta_0)}X.
\]
The last ratio is read on the side containing $m_0$.
Similarly $u=(X/N)(Nu/X)$. In each case $U_*/k$
is $(X/N)A_1A_2$ with $A_1,A_2$ bounded quantities
from the short and long sides respectively. Labels
unused in the initial list can be assigned zero.
The comparisons between sides have already been
separated, independently of $h$.

Partition $A_2$ into $O(T)$ intervals of width
$\le 1/T$ centred at $v$. Put $e(-h(X/N)A_1v)$ on
the short side. Expand the remaining exponential
in its Taylor series with $(T(A_2-v))^j$ on the long
side at degree $j$. The bounds on the coefficients
are summable uniformly, since $|h|X/(NT)\le1$.
At fixed degree the long coefficients grouped by
$d,n_0,v$ have sum of squares $\ls D$. Each initial
decomposition goes into just one interval and the
multiplicity at $d,n_0$ is divisor bounded. Apply
Cauchy's inequality on $d,n_0,v$ and \eqref{eq:longnorm}
for each of the $O(T)$ possible $v$. This gives the
factor $\sqrt T$.

\subsect{Two parameters for Type I}
In every term with a free variable in
Section~\ref{sec:sieve}, $m_0$ is on the outer side.
We may maximise separately over its possible
decompositions at fixed $m,\theta$ at a divisor cost.
The second choice in \eqref{eq:twoends} gives a
coefficient on this side depending on $h$, which
is already allowed. For the first choice, when
$M\ll L$ use partial summation in $d$ for each
$h,m,\theta$ in the proof of \eqref{eq:first}.
Even using the full cost $O(T)$ here suffices since
$T\ll N^{1/38+1/34}$ and
$\sqrt{WL}\, T(L^2N^{-1/4}+LW/N)\ll1$.
On $L\ll M\ll K^{1/3}$ apply Type~II.

It remains to consider $K^{1/3}\ll M\ll\sqrt K\,L$.
Take $j=2,R\asymp L^2$ in \eqref{eq:costI}. In the
part $l\le w$ of the cut, \eqref{eq:polar} gives
\[
 \frac{Q(v)}D=(A_g l/P_0+B_g w/R)^2+O_F(R^4/D^2)
\]
with $A_g,B_g$ bounded by the column estimates in
Section~\ref{sec:bases}. For $w<l$ interchange $P_0,R$
in this formula. For each $g$ choose $v_0$ once,
independently of the modulus labels. The interval
conditions still use half-integers exactly as before.
For the phase choose $\varphi$ smooth of compact
support agreeing with the reciprocal on $[1,2]$.
Replace $D/Q(v)$ by $\varphi((A_g l/P_0+B_g w/R)^2)$.
The error after division by $K\sqrt H$ in the original
sum is $\ls \sqrt H\, T R^4/D^2\ll1/\sqrt L$ since
$D\gg\sqrt N/L$ and $L\le N^{1/34}$.

Cover the two parameters by $O(T^2)$ squares of
side $1/T$. In each write $A_g=A'+x/T,B_g=B'+y/T$
about the centre. The multiplier of $\varphi$ in
the phase is $-h U/(mD)$ of size $O(T)$.
Multiply the exponential by a fixed smooth function
supported in $(-2,2)^2$ equal to one on $[-1,1]^2$
in $x,y$. The derivatives of every fixed order are
bounded uniformly, since $l/P_0,w/R$ are bounded
in the part under consideration. Its Fourier series
on the square of period four has an absolutely
summable majorant independent of the other data.
At each Fourier index the coefficient divided by
the majorant is allowed in the extension of
Lemma~\ref{lem:moment}. The choice of square and
the character in $x,y$ still depend on $g$.

In the fourth moment of the maximum in
Section~\ref{sec:orders}, sum also over the squares.
The fourth root costs $O(\sqrt T)$. Take the triangle
inequality over the Fourier indices with their
summable majorant. The pointwise errors in the cut
need no further maximum. This proves \eqref{eq:move}.
\end{proof}

%% file: divisors.tex
\section{Counting divisors in an integer interval}\label{sec:divisors}

Keep the lists of \eqref{eq:list} and now allow
$1\le N\le X^{38/37}$. We can use \eqref{eq:WL}
to define $A_*,W,L$ throughout this range. Give each
triple an interval $E\subset[X,2X]$ in the variable $n$.
For the discrepancy of an interval with moving ends,
compare Martin and Sitar \cite[Theorem~1.2]{MS}. We
will estimate the phases at the two ends directly,
using the following conditions.
\begin{enumerate}
\item At given $x$ and $m_0,\theta_0$, the test $x\in E$
is an interval condition on $d_0$, or a bounded union
of disjoint such intervals.
\item On fixing $m_0,\theta_0$ the nonempty cases can
be partitioned into a bounded number of intervals in
$d_0$. On each, every endpoint of $E$ has one of the
forms \eqref{eq:twoends} up to $O(1)$.
\end{enumerate}
We require uniform bounds and consistent choices of
the endpoint functions on each list obtained by
this partition. The two endpoints can use different
choices. A constant endpoint is allowed.

\begin{thm}\label{th:integer}
Under these assumptions
\begin{equation}\label{eq:int}
 \abs{\sum w\left(\#\{n\in E\cap\Z:n\equiv r\bmod k\}
                            -\frac{|E|}k\right)}
   \ls \sqrt{NX/L}=
   \begin{cases}
     N^{33/68}X^{1/2}&N\le X,\\
     N^{37/68}X^{30/68}&N\ge X .
   \end{cases}
\end{equation}
\end{thm}
\begin{proof}
For $N\le X^{34/35}$ the elementary bound $\ls N$
suffices. Otherwise periodise $\ind_{E/k}$ on the
circle and evaluate at $r/k$. The constant Fourier
coefficient is $|E|/k$. Convolve with a nonnegative
smooth kernel of mass one and radius
$\omega=X^\eta/W$, for arbitrarily small fixed
$\eta>0$. At an endpoint the error is bounded by
a fixed smooth bump dilated to a constant multiple
of this radius and centred at $U_*/k$. Indeed the
endpoint uncertainty is $O(1/k)$ on this scale.
This works for singletons as well as intervals
longer than a period. Use the original length in
the constant term and absolute weights for the
two bumps, whose constant terms cost $\ls N\omega$.
The list with absolute weights is admissible since
$\operatorname{Var}|G|\le\operatorname{Var}G$.
By rapid decay the tails beyond $W$ are negligible.

For blocks $H/2<|h|\le H\le W$ with $H\ge N/X$,
the interval coefficient is the difference of the
phases at the two ends divided by $2\pi i h$,
times the kernel multiplier. Replacing the ends by
the expressions \eqref{eq:twoends} costs $O(1/k)$
per coefficient, hence $\ls W$ in total. The bump
coefficients also have the form of an endpoint phase
times a coefficient $\ll1/H$ common to the list.
Thus Lemma~\ref{lem:move} gives
\[
           \ls N\sqrt{(1+HX/N)/(HL)}\ll\sqrt{NX/L}.
\]

For $H<N/X$ keep both ends together in the integral
\[
      \frac XN\int_1^2\ind_E(Xv)\frac Nk
                                         e(-hXv/k)\dd v
\]
before multiplying by the kernel multiplier.
For fixed $v$ the factor $(N/k)e(-hXv/k)$ is bounded
and its derivative in $k$ is $O(1/N)$. Use partial
summation in $k$ under the integral. The tests on
$d_0$ at fixed $v$ and each truncation of $k$ are
common to all frequencies. Hence Lemma~\ref{lem:move}
with $U_*=0$ costs $\ls X\sqrt{H/L}\le\sqrt{NX/L}$,
using the common bounds for the derivatives as well.
For the bumps the coefficients are $\ll\omega$ and
$T\ll1$, giving $\ls N\omega$ since $H\le W\le L$.
Now $N/W\le\sqrt{NX/L}$. Summing the blocks and
adjusting $\eta$ proves \eqref{eq:int}.
\end{proof}

\subsect{Two applications}
Take $m_0=1$, the prime indicator and $E=I$ to
prove \eqref{eq:primefactor} by summing dyadic
intervals, treating $p\le 2$ directly. The same
calculation gives absolute
values separately for each $m_0,\theta_0$ in
\eqref{eq:int} by choosing the phases of $\alpha$.
In particular the fixed endpoints can be chosen
separately for these labels.

Take $f=\lambda$ or $\mu$, $I\subset[X,2X]$ an
interval, $R_n=C\sqrt{F(n)}$ with $C>0$ allowed
to depend on $X$. Uniformly for $J_0\subset[1,X^{1+\kappa}]$
an interval, $0\le\kappa<1/37$ fixed, we have
\begin{equation}\label{eq:twodiv}
 \abs{\sum_{n\in I\cap\Z}
   \sum_{\substack{d_1,d_2\le R_n\\d_1d_2\in J_0}}
   f(d_1)\mu(d_2)
     \left(\ind_{d_1d_2\mid F(n)}-\frac{\rho(d_1d_2)}{d_1d_2}\right)}
                         \ls X^{1-\delta_0}.
\end{equation}
To see this take $m_0=\min(d_1,d_2)$,
$d_0=\max(d_1,d_2)$, assigning equality to just one
order. Intersect $I$ with $\sqrt{F(n)}\ge d_0/C$.
The active moving end is
$k/(m_0 C\sqrt a)+O_F(1)$. Monotonicity gives both
interval requirements. Thus \eqref{eq:int} applies,
and the change from real length to the integer count
in the reference term costs $\ls1$ for each dyadic
interval of $k$. A possible term at $k=1$ is immediate.

\subsect{The remaining three factors}
Write $L_0=\log X$, $\ell_0=\log L_0$ and choose
\[
  U=L_0^\eta,\quad 0<\eta\le0.486,\qquad
  R_n=\sqrt{F(n)}e^{-U},\quad 0<\kappa<1/37 ,
\]
where $\eta,\kappa$ are fixed. In particular $\eta$
lies below the constant in \cite[(1.2)]{Bands}.
We obtain
\begin{equation}\label{eq:remainder}
    \sum_{n\in I\cap\Z}f(F(n))
       =-\sum_{n\in I\cap\Z}
           \sum_{\substack{d_1 b' d_2=F(n)\\ d_1,d_2\le R_n\\
                            d_1d_2>X^{1+\kappa}}}
                         f(d_1)\mu(d_2)+o(X).
\end{equation}
For $B_0$ sufficiently large and fixed we may also
require, writing $k=d_1d_2$,
\begin{equation}\label{eq:curve}
                 k\min(d_1,d_2)^3>X^2 L_0^{-B_0}.
\end{equation}

Indeed, \cite[Theorem~1.1]{Bands} with
$W=\sqrt{L_0}/\ell_0$ gives \eqref{eq:remainder}
with lower cutoff $Xe^W$, with or without
\eqref{eq:curve}. Apply \eqref{eq:twodiv} to the
difference. At fixed $m_0$, \eqref{eq:curve} is a
lower cutoff on $d_0$, so the proof applies unchanged.
The reference sum on the difference is
$O_{F,A}(X L_0^{-A})$ for every fixed $A>0$ by
\cite[\S2, Local densities]{Bands}. Indeed
$d_2\gg_F e^{U+W}$, and the new upper cut on $k$
preserves the interval of $d_2$ at fixed $n,d_1$.

The divisor test in \cite[Theorem~1.2]{Bands}
is compatible with both restrictions. To be precise,
take $V_0=\sqrt{L_0}\ell_0^2$, fix $0<\delta<1/4$
and put
\[
 J_1=\begin{cases}
  C_1\ell_0& k\le X^{5/4-\delta},\\
  C_1\ell_0^2& k>X^{5/4-\delta}.
 \end{cases}
\]
For sufficiently large fixed $C_1$, when imposing
\eqref{eq:curve} we can further discard the terms with
$k\le X^{5/4} e^{-V_0}$ for which a divisor $d\mid k$
satisfies
\[
                 (k/X)e^{J_1}\le d
                          \le (X^2/k)^{1/3}e^{-J_1}.
\]
Here we apply the proof of that theorem to the
discarded terms with $k>X^{1+\kappa}$ only. In
\cite[\S15]{Bands} this intersects the intervals
of $\log k$ with a fixed half-line. The selection
of a single divisor is unchanged. For the discrepancy
estimate the added test is one more comparison of the
two factors of $k$, costing $O(L_0)$ and absorbed
by increasing $C_1$. The upper bounds for the strips
use positive weights and may drop this test. For the
reference term in \cite[\S16]{Bands}, in the notation
of that section the additional condition is
\[
      \log i+\log j>(1+\kappa)L_0-
                \log(A_1 h l)-\log(A_2 h'l').
\]
This is one of the allowed inequalities with coefficients
$(1,1)$ and fixed threshold before subtracting the two
logarithms. In particular it introduces no new endpoint
depending on a split of $A_1 A_2$. The same bounds
$O_{F,\delta}(X/L_0)$ for the discrepancy and
$O_F(X/\ell_0^2)$ for the reference therefore apply.

Under \eqref{eq:curve} we have
$\min(d_1,d_2)>X^{1/4}e^{U/5}$, since
$\max(d_1,d_2)\ll_F Xe^{-U}$. The free factor satisfies
$e^{2U}\le b'\ll_F X^{36/37+\eps}$ on choosing $\kappa$
sufficiently close to $1/37$. These conditions still
allow all three factors to have order $X^{2/3}$.
We obtain no cancellation estimate for the remaining
sum, even for $F(n)=n^2+1$. For a result on
$\mu(n^2+h_0)$ averaged over $h_0$, see
Grimmelt, Merikoski, Pandey and Pascadi
\cite[Theorem~1.3]{GMPP}.

%% file: inverse.tex
\section{How far the divisor cutoff can move}\label{sec:inverse}

We record an application to the truncated inverse in
\cite{Plateau}. For $f=\lambda$ or $\mu$ put
\[
  S_y=\ind_{[1,y]},\quad B_y=\ind-S_y,\quad
  F_y=(f*\ind)* S_y^{*-1},\qquad c_j=f*\mu^{*(j-1)}.
\]
Here $\ind$ is the constant arithmetic function one
and the inverse is for Dirichlet convolution. Put
$m=F(n)$, keeping $y$ fixed at its value for the
given $m$ throughout the inversion. Take $V=\ind_{(1,2]}$
or a real smooth function of compact support in
$(1,2)$ with integral one.

\begin{thm}\label{th:inverse}
For $0<\nu<1/37$ and every fixed $A>0$ we have
\begin{equation}\label{eq:inverse}
 \sum_n V(n/X) f(m)=
 \sum_{\substack{n\\P^+(m)\le X^{-\nu}\sqrt m}}
       V(n/X) F_{X^{-\nu}\sqrt m}(m)+O_{F,\nu,V,A}(X(\log X)^{-A}).
\end{equation}
The same holds without the prime restriction. The
uniform formula of \cite[Theorem~1.2]{Plateau} holds
for $0<\kappa<1/37$ with exponent
\begin{equation}\label{eq:deltas}
 \delta=\begin{cases}
           (1-37\kappa)/68 & V=\ind_{(1,2]},\\
 \max\big((1-39\kappa)/56,(1-37\kappa)/60\big)
                                          & V\text{ smooth}.
         \end{cases}
\end{equation}
Consequently \cite[Theorems~1.3 and 1.4]{Plateau}
hold under the same respective hypotheses on the
discriminant and zeros for $0<\nu<1/105$ in the first
case and $0<\nu<1/95$ in the second.
\end{thm}

For instance, in the fundamental discriminant case,
put
\[
  G(X)= X^{-1}\sum_n V(n/X)
                    \left(F_{X^{-\nu}\sqrt m}(m)-f(m)\right)
\]
and let $\Theta$ be the supremum of the real parts
of the nontrivial zeros of the Dedekind zeta function
of $\Q(\sqrt{\Delta_F})$. The conclusion about its size is
$\limsup_{X\to\infty}\log |G(X)|/\log X=-2\nu(1-\Theta)$.
The earlier ranges were $\nu<1/167$ and $\nu<1/111$,
respectively. The range for \eqref{eq:inverse} was
$\nu<1/55$.

\begin{proof}
It suffices to prove the two density estimates of
\cite[Proposition~3.1]{Plateau} with \eqref{eq:deltas}.
Indeed the computations of the densities in \cite[\S4]{Plateau}
cost $O_\eps(X^{-(1-\kappa)/2+\eps})$ or better in the mean.
The expansion there uses $(t\sqrt m)^3>m$ for
$t\ge X^{-\kappa}$, valid here. The removal of prime
factors above $X^{-\nu}\sqrt m$ in \cite[\S4]{Plateau}
only needs that cutoff to exceed a fixed multiple of
$X^{2/3}$ and the square-divisor estimate there. The
oscillation argument in \cite[\S6]{Plateau} requires
$\delta>\nu$ at $\kappa=\nu$, which gives the stated
ranges.

Take $s,t\in[X^{-\kappa},X^\kappa]$. The two divisor sums
to be replaced by their densities are
\begin{align*}
  (c_2*B_{t\sqrt m})(m)&=\sum_{q\mid m} c_2(q)\ind_{tq<\sqrt m},\\
  (c_3*B_{s\sqrt m}*B_{t\sqrt m})(m)&=
     \sum_{d<1/(st)}c_3(d)\sum_{q=dj\mid m}
                              \ind_{tq<\sqrt m<q/(ds)}.
\end{align*}
As in \cite[(2.1)--(2.3)]{Plateau} they arise by
expanding the inverse with $s=t$. Replacing by densities
means integrating $V(r)$ in $1\le r\le2$ with $F(Xr)$
in place of $m$ and $\rho(q)/q$ in place of
$\ind_{q\mid m}$, after dividing the original sum on
$n$ by $X$. We have $q\ll_F X^{1+\kappa}$. For
$q\le X^{1-\delta}$ counting each root on an interval
and partial summation suffice. In a remaining dyadic
interval $q\sim N$, the first sum uses $m_0=1$, $g=c_2$
and the second $m_0=d<X^{2\kappa}<\sqrt{2N}$, $g=1$.
For the sharp interval the active moving ends are
$tq/\sqrt a+O_F(1)$ and $q/(ds\sqrt a)+O_F(1)$.
Nonemptiness is an interval condition at fixed $d$
since $dst<1$ and $F$ is increasing on $[X,2X]$.
Theorem~\ref{th:integer} proves the assertion.

\subsect{Smooth weights}
Write $\delta_1$ for the second exponent in
\eqref{eq:deltas}. Use $y=n/q$ and periodise
$V(qy/X)$ with the indicated root cuts. Let $\xi$
denote the increasing inverse of $\sqrt F$ at large
arguments. Each of the cuts is at a point of the form
\[
   y_*(q)=\xi(c'q)/q=c'/\sqrt a-b/(2aq)+O_F(1/(c'q^2)),
                        \qquad y_*'(q)\ll_F N^{-2}
\]
with $c'=t$ or $1/(ds)$. This follows by differentiation
of the explicit square root since
$c'q\gg X^{1-\delta_1-\kappa}$.

Use the smoothing of \cite[\S3]{Plateau} with radius
$\omega=X^\eta/N^{1/38}$, taking $\eta>0$ sufficiently
small. Use a fixed smooth kernel of mass one and moments
of orders one through $J-1$ equal to zero, obtained by
a linear combination of distinct dilations. At the two
possible jumps use nonnegative smooth majorants of
width $O(\omega)$ as before. On the other translates,
Taylor's theorem costs in total before division by $X$
\[
                  \ls (N+X)(\omega N/X)^J .
\]
This is negligible for $J$ sufficiently large since
$\omega N/X\ll X^{\eta-(1-37\kappa)/38}$. The tails
beyond $N^{1/38}$ are negligible. The constant terms of
the majorants cost $\ls N\omega\ll X^{1-\delta_1+\eta}$
up to the allowed loss.

For $H/2<|h|\le H\le N^{1/38}$ let $b_h(q)$ denote the
Fourier coefficient of the smoothed function. We have
\begin{equation}\label{eq:var}
   \sup_q(|b_h(q)|+N |b'_h(q)|)
               \ll_V \min(X/N,1/H)+1/N
\end{equation}
uniformly in $d$ when present, for $q$ varying over
the real dyadic interval. Indeed integrate $V(qy/X)e(-hy)$
between the cuts. The length of support or integration
by parts gives the minimum, also for the integrand
with $V$ replaced by $vV'(v)$. The differentiated
endpoints give $O_V(1/N)$ after multiplication by $N$.
The kernel multiplier is independent of $q$.
The jump majorants also satisfy \eqref{eq:var} by
$\omega\ll X/N$, rapid decay after $1/\omega$ and
$H y_*'(q)\ll1/N$. Both majorants may be retained
when the cuts miss the support.

For the first sum use \eqref{eq:energy} for $c_2$ or
$|c_2|$ after partial summation, with the common bound
on the derivatives in \eqref{eq:var}. By Cauchy's
inequality the block costs
\[
                 \ls N\min(X/N,1/H)\sqrt{H/Y(N,H)} .
\]
The largest bound occurs at $H=A_*$ up to constants.
For $N\le X$ this gives $\ls N^{55/56}$, and for
$N\ge X$ it gives $\ls X\sqrt{A_*/Y(N,A_*)}$.
The latter bound increases with $N$ at fixed $X$.
At $N=X^{1+\kappa}$ the two branches of $Y$ give
\eqref{eq:deltas}, changing at $\kappa=1/67$.

For the second sum use partial summation separately
for each $d$. With $d\sim M$ the first bound of
\cite[Proposition~4.1]{Neighbors} sums the absolute
maxima over the intervals at fixed frequency. By
\eqref{eq:var} the block costs
$\ls N(M^2 N^{-1/4}+MH/N)$, using $O(1/H)$ for the
supremum and variation. This is $\ls X^{1-\delta_1}$
since $M\le X^{2/37}$ and $N\ll X^{38/37}$.
Summing the dyadic intervals and adjusting $\eta$
completes the proof.
\end{proof}

The right side of \eqref{eq:inverse} has altered weights.
For example $F_y$ for $f=\mu$ is a convolution inverse,
which can take values of magnitude greater than one.
The smaller support alone does not give a mean of zero.

%% file: references.tex
\subsect{Assistance and verification}
OpenAI Codex (GPT-6) provided substantial assistance with
the research, proofs, drafting, literature search,
programming and internal reviews. No part is claimed
to have been verified and understood by a human.
The supplementary files \texttt{Arcs.lean} and
\texttt{arcs\_checks.py} check selected algebraic
identities, finite examples and exponent comparisons.
They do not verify the analytic estimates or the main
theorems.

\Needspace{10\baselineskip}
\begingroup
\fontsize{10.5pt}{13pt}\selectfont

\endgroup